\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[A second-order term for odd polygon animals]{Minimum hulls of odd polygon animals\\ to second order}
\newcommand{\area}{\operatorname{area}}
\begin{abstract}
We determine the coefficient of $n/k^2$ in the minimum
hull area of $n$ connected regular $k$-gons as $k$ tends
to infinity through odd multiples of three. With apothem
one half the answer is
$\frac{\sqrt3}2 n(1+\pi^2/k^2)+O(\sqrt n+n/k^3)$,
even for paths with no extra contacts. Half the correction
comes from the two orientations of the cells. To obtain
the other half we count pairs of incident tree edges, using
the leaves to account for exceptions. A pair of almost
opposite walks permits fine adjustment of the separation
between consecutive rows.
\end{abstract}
\maketitle

\section{Introduction}
Let $H_k(n)$ be the least convex hull area of $n$ regular
$k$-gons of apothem $1/2$ with disjoint interiors, connected
through whole sides. Use $H_k^p(n)$ if the cells must form
a path with no contacts between nonconsecutive cells.
The question of determining the minimum and its minimizers
is posed by \cite[II.10 and II.11(6)]{K}. For the
connectivity convention see also the authors of the enumeration study \cite{KK}.
Put
\[
        D=\sqrt3/2,\qquad t=\pi/k.
\]
A companion paper \cite{O} gives the order of the excess over
$Dn$ for odd $k$. The term proportional to $n$ is of order
$n/k$ if $3\nmid k$ and $n/k^2$ otherwise. Here we identify
the coefficient in the latter case.

\begin{theorem}\label{main}
For odd multiples $k$ of three tending to infinity, uniformly
in $n\ge1$, there is an absolute constant $C$ such that
\begin{align*}
 Dn(1+t^2)-C(1+nt^3)&\le H_k(n)\le H_k^p(n)\\
                    &\le Dn(1+t^2)+C(\sqrt n+nt^3).
\end{align*}
In particular, for either minimum, if $n/k^4\to\infty$ then
\[
           k^2\left(\frac{H_k(n)}{Dn}-1\right)\longrightarrow\pi^2 .
\]
\end{theorem}

The lower bound can be understood by starting at a nearly
regular triangular packing of the centres. Each centre has
three directions in which a neighbour cannot share a side.
Counting those directions supplies only half the desired
correction. The missing contribution is forced by the way
the whole-side edges fit together, even though their spanning
tree may branch. We keep the argument local, since a perimeter
error in the lower bound could change the coefficient for long,
thin animals.

\section{Truncating the cells at the boundary}
We first record the local area estimates and explain the
boundary issue. Suppose $n\ge2$ and let $P$ be the hull of
the centres, which have mutual distances at least one.
Write $B$ for the closed unit disk. The hull of the polygons
contains $P+\tfrac12 B$. Cut the Voronoi cell of each centre
$z$ by $z+RB$, where $R=1/\sqrt3$. Denote its area by
$D+\delta_z$ and its area inside $P+\tfrac12 B$ by $D+e_z$.

\begin{lemma}\label{cap}
One has $\delta_z\ge0$ and, with at most $O(1)$ exceptional centres, $e_z\ge\min(\delta_z,c_0)$
for an absolute $c_0>0$. When $\delta_z$ is sufficiently
small, $e_z=\delta_z$ and six neighbours at distances
$l_i=1+O(\delta_z)$ have directions within $O(\delta_z)$
of a rotated regular hexagon. They include every unit neighbour.
In this case
\begin{equation}\label{derivative}
 \delta_z\ge\frac{1}{2\sqrt3}\sum_{i=1}^6(l_i-1)-O(\delta_z^2).
\end{equation}
\end{lemma}
\begin{proof}
Recall the cap argument of \cite{O}. A neighbour at distance
$l<2R$ removes a cap of angular half-width
$a=\arccos(l/(2R))\le T=\pi/6$. Two open caps cannot overlap
even on the bounding circle. Otherwise three centres within
distance $R$ of a common point, at least two strictly closer,
would include a pair at distance less than one by considering
an angle at most $2\pi/3$. Put $g(a)=a-\sin a\cos a$,
$h=g(T)/T$. Direct subtraction using $R^2(\pi-6g(T))=D$
gives
\[
 \delta_z/R^2=h\left(\pi-\sum a\right)+\sum(ha-g(a)).
\]
Strict convexity and the endpoint derivatives of $g$ give
$ha-g(a)\gg\min(a,T-a)$. The total uncovered angle and the
sum of errors in rounding the half-widths to $0,T$ are
$O(\delta_z)$. Thus for small deficit six round to $T$,
giving the claimed positions. No seventh neighbour within
$2R$ is possible then. Indeed it would be within angle
$\pi/6+O(\delta_z)$ of one of the six, at distance from
that neighbour less than one by the cosine law, uniformly
for radial distances in $[1,2R]$. Differentiation of
$-R^2g(\arccos(l/(2R)))$ at one gives $1/(2\sqrt3)$,
proving \eqref{derivative}.

We must also control the caps lost on intersecting with
$P+\tfrac12B$. Let $U$ be the closed set of unit normals
$u$ for which $\max_{x\in P}\langle u,x-z\rangle\le R-1/2$.
Only these normals can cut the disk. Each makes an angle
greater than $80^\circ$ with every neighbour direction,
since centre distances are at least one. In particular if
$U$ is nonempty a sector of angle $90^\circ$ is uncovered
by neighbour caps, so $\delta_z$ is bounded away from zero.

There are only $O(1)$ centres where $U$ contains two normals
making an angle in $[1^\circ,179^\circ]$. To prove this,
assign the two normals to bins of angular diameter
$\eta=10^{-4}$ radians. For centres $z,z'$ assigned to the
same pair of bins, let $u,v$ be the chosen normals at $z$.
Then for $w=u,v$,
\[
 |\langle w,z'-z\rangle|\le R-1/2+\eta|z'-z|.
\]
One side follows from the support condition at $z$, the other
from that at $z'$. Inverting the two by two system gives
$|z'-z|\le2(R-1/2+\eta|z'-z|)/\sin(1^\circ)$.
Thus the diameter in each class is bounded, and so is its
size by unit separation. There are only a fixed number of bins.

At all remaining centres with $U$ nonempty, its normals lie
within $1^\circ$ of one direction or its opposite. For each
occupied cluster choose a representative in $U$. The sectors
of radius $45^\circ$ about the representatives are disjoint
and uncovered by neighbour caps. Each contributes at least
$R^2 h\pi/4$ to $\delta_z$ by the first term of the cap formula.
Within a cluster the removed area is at most
\[
 R^2g(T)+\tfrac12 R^2(2\pi/180)<R^2h\pi/4 .
\]
Indeed enlarge all cuts to those at distance $1/2$ and
sweep the cap through an interval of length at most $2^\circ$.
On each concentric circle the angular length increases by
at most that interval length. This leaves a fixed positive
surplus. When $U$ is empty there is no loss at all.
\end{proof}

\section{Forced separations}
Choose a spanning tree of whole-side contacts. Cells have
two types, interchanged across every tree edge, since a
neighbour is a translate of the negative polygon. Fix a
large absolute constant $K$ and call a centre good when
$\delta_z\le Kt^2$. All constants below may depend on this
fixed $K$. Write $b$ for the number of other centres, called bad. We
take $t$ sufficiently small throughout.

Each good centre has a unit tree neighbour. Anchor the
regular hexagon of Lemma~\ref{cap} at that direction.
The six rays are then exact multiples of $t$ from a fixed
side normal, since $3\mid k$. They alternate between side
normals and their negatives since $k/3$ is odd. Call the
latter three \emph{forbidden} at this centre. The actual
neighbours deviate by $O(t^2)$, whereas different grid
directions are at least $t$ apart. Thus a whole-side contact
must be exactly on an allowed ray. Across a pair of good
neighbours the assigned rays are opposite, by the same
spacing argument. Neighbourhood is reciprocal for such
pairs, since a distance $1+O(t^2)$ puts the other centre
among the six.

Let $\mathcal E$ consist of these unordered good pairs and
$f_e$ count the forbidden ends of $e$. Write $l_e$ for
the distance. We claim
\begin{equation}\label{basic}
                  l_e-1\ge f_e t^2/4-O(t^3).
\end{equation}
For like types exactly one end is forbidden. The difference
body has apothem $(1+\sec t)/2$, since the support values
add on the two sets of side normals, giving the claim.
For unlike types both ends are allowed or both forbidden.
In the second case the difference body is twice the first
polygon and the direction misses its nearest side normal by
$t-O(t^2)$. Thus the radial distance to the boundary is
at least $\sec(t-O(t^2))=1+t^2/2-O(t^3)$.
The allowed case uses only $l_e\ge1$.

\begin{lemma}\label{wedge}
For each pair of tree edges incident at a good centre $A$,
let $X$ be the neighbour in the intervening sector of angle
$120^\circ$. Suppose $X$ is good. Then either
\begin{enumerate}
\item $X$ has the type of $A$ and $|X-A|\ge1+t^2-O(t^3)$, or
\item $X$ is a leaf of the tree.
\end{enumerate}
No edge $AX$ is counted twice in the first alternative,
and no leaf is used twice in the second.
\end{lemma}
\begin{proof}
Translate $A$ to zero and rotate so that the two tree
neighbours are $B_\pm=(\pm D,-1/2)$. Then
$X=(a,-1-u)$ with $a,u=O(t^2)$. All directions in this
picture within $O(t^2)$ of a hexagon ray use that ray.
In particular $X$ sees $A,B_+,B_-$ among its six neighbours.

If $X$ has the type of $A$, its two directions towards
$B_\pm$ are forbidden, since the rays $(\pm D,1/2)$
are opposite the allowed rays at $A$. Both pairs have
unlike types. Therefore
\[
            (D\pm a)^2+(1/2+u)^2\ge1+t^2-O(t^3).
\]
Averaging gives $u\ge t^2-O(t^3)$, as desired. The edge
$AX$ is forbidden at $A$ and allowed at $X$, so it can
only arise from $A$, where the sector is unique.

If $X$ has the other type, its allowed rays point towards
$B_\pm$ and vertically down. The first two cannot give
whole-side contacts, since $B_\pm$ have the same type
as $X$. Thus its only tree edge points down. This determines
the opposite ray towards $A$ and hence the unique neighbour
on it. The pair of tree edges at $A$ is then determined.
\end{proof}

\begin{figure}
\centering
\begin{tikzpicture}[scale=2.05]
\foreach \x/\y/\lab in {0/1/A,-.866/.5/B_-,.866/.5/B_+,0/0/X}{
 \draw[gray!65] (\x,\y) circle (.48);
 \node[fill=white,inner sep=1pt] at (\x,\y) {$\lab$};
}
\draw[very thick,blue!65!black] (-.76,.56)--(0,1)--(.76,.56);
\draw[dashed] (-.76,.44)--(0,0)--(.76,.44);
\draw[red!70!black,thick] (0,.12)--(0,.91);
\node[fill=white,inner sep=1pt] at (0,1) {$A$};
\node[fill=white,inner sep=1pt] at (0,0) {$X$};
\draw[->] (0,-.15)--(0,-.71);
\end{tikzpicture}
\caption{The limiting positions in Lemma~\ref{wedge}. If $X$
has the type of $A$, both dashed distances force $AX$ to
increase. Otherwise the arrow gives the only possible tree
direction at $X$.}
\end{figure}

\section{Counting the extra contribution}
Every centre has at most six neighbours at distance
$1+O(t^2)$ or less, with a fixed constant in the error,
by angular separation. Hence $\sum_{e\in\mathcal E}f_e
\ge3(n-b)-6b$. Let $L$ be the number of leaves. At a
vertex of degree $j\ge1$,
\[
               \binom j2\ge 2j-3+\mathbf1_{\{j=1\}}.
\]
Summing gives at least $n-4+L$ pairs of incident tree edges.
Discard at most $15b$ pairs centred at bad vertices and
at most $6b$ with bad intervening neighbour. By
Lemma~\ref{wedge} at least $n-4-21b$ distinct edges
therefore improve on \eqref{basic} by $3t^2/4-O(t^3)$.
In particular
\begin{align*}
 \sum_{e\in\mathcal E}(l_e-1)
 &\ge \tfrac14 t^2(3n-9b+3(n-4-21b))-O(nt^3)\\
 &=\tfrac32 t^2(n-2-12b)-O(nt^3).
\end{align*}
In summing \eqref{derivative} at good vertices each such
edge occurs twice. At the other vertices Lemma~\ref{cap}
gives $e_z\ge Kt^2$ except for a bounded number, where
$e_z\ge-D$ suffices. Thus
\[
 H_k(n)\ge Dn+D t^2(n-2-12b)+Kbt^2-O(1+nt^3)
\]
when the animal is minimizing. Choosing $K=20$ proves the
lower bound. The case $n=1$ is absorbed in the constant.

\begin{corollary}
Suppose $k\to\infty$ through odd multiples of three,
$n/k^4\to\infty$, and the hull area is
$Dn(1+t^2)+o(nt^2)$. For any choice of spanning trees,
all but $o(n)$ centres are good with $K=20$. All but
$o(n)$ leaves are the intervening neighbours in the second
alternative of Lemma~\ref{wedge}. For each fixed $\epsilon>0$,
all but $o(n)$ good pairs satisfy
\[
 \left|l_e-1-\tfrac14(f_e+3w_e)t^2\right|\le\epsilon t^2,
\]
where $w_e=1$ for the edges counted in the first alternative
and zero otherwise.
\end{corollary}
\begin{proof}
The positive coefficient $K-12D$ of $bt^2$ gives the first
assertion. Each unused leaf improves the count of improved
edges by one, since only the leaves used in the second
alternative need to be subtracted. Thus their number times
$t^2$ is $o(nt^2)$. Finally the individual errors inside the
absolute value are bounded below by $-O(t^3)$. Their sum
is at most $o(nt^2)$, by the same area estimate with the
actual edge lengths. This proves the last assertion.
\end{proof}

\section{Adjusting a connection between rows}
Use type $A$ with side normals $-\pi/6+2t\mathbb Z$ and
type $B$ with the opposite normals. Consecutive steps at
angles $-\pi/6,\pi/6$ from type $A$ translate it by $(2D,0)$.
We will use long rows of these pairs. The following refinement
of the connecting walk in \cite{O} is needed because an
error of order $t^2$ in its horizontal displacement would
affect the coefficient.

\begin{lemma}\label{walk}
There is a walk of $46$ allowed unit steps from type $A$
to type $A$ with displacement $V=(28D+x,y)$ satisfying
\[
 |x|\le100t^3,\qquad
          1+t^2+300t^3\le y\le1+t^2+500t^3 .
\]
It consists of eight descending steps, a central walk of
thirty steps and eight ascending steps. The first and last
groups have limiting angles within $20^\circ$ of the downward
and upward vertical respectively.
\end{lemma}
\begin{proof}
We recall the central walk from \cite{O}. Number the steps
from zero. Start with directions $-\pi/6$ through index $12$,
except at $3,9$ where the direction is $-\pi/2$. All later
directions are $\pi/6$. Add the following multiples of $t$
to the first thirteen angles:
\[
          0,1,0,8,0,1,0,-1,0,-8,0,-1,0 .
\]
For indices $13$ through $29$ add zero at odd indices and
$t$ at the first four even indices, $-t$ at the last four.
All directions are allowed, by oddness of $k/3$. Pairing
opposite offsets gives the sum
\begin{align*}
 V_0&=(D(16+12\cos t),1+2\cos t-2\cos(8t))\\
    &=(28D,1)+t^2(-6D,63)+O(t^4).
\end{align*}

Choose two unit vectors $u,v$ satisfying
\[
                 32(u+v)=(-6D,62-400t).
\]
The right side has limiting norm $\sqrt{3871}<64$.
Take the two vectors symmetrically about its direction.
Their limiting deviations from vertical are bounded by
$\arctan(6D/62)+\arccos(\sqrt{3871}/64)<20^\circ$.

First plan the eight ascending steps, four near $u$ and
four near $v$. Round each independently to the nearest
direction allowed by its position, breaking ties consistently.
Within each group of four, positions one and three agree,
as do two and four. Use the negatives of this rounded list
in reverse order for the eight descending steps before the
central walk. This is legal since the reverse positions have
opposite parity. Finally rotate the first two ascending
steps of each group by $4t$ and the last two by $-4t$.
This preserves legality. For a pair with rounded direction
$w$ the net change is $-2(1-\cos(4t))w$. There are four
pairs and each rounded vector differs from its target by
at most $t$. Thus
\[
           |V-V_0+32t^2(u+v)|\le64t^3+O(t^4).
\]
The estimates follow, including the positive margin in height.
\end{proof}

\section{A path attaining the coefficient}
Choose $J=\lceil\sqrt n\rceil$ and
$L=\max(5000,\lceil n/(2J)\rceil)$. At each $P_j=jV$,
$0\le j<J$, start a row going left with centres
\[
 P_j+(-2iD,0),\qquad P_j+(-(2i+1)D,-1/2),\qquad 0\le i\le L.
\]
The first is of type $A$, the second of type $B$. For
each pair of rows $j,j+1$ with $j$ even, extend the two
right ends by identical links, first at $-\pi/6$ and then
with thirty-nine directions nearest to the downward vertical
on the available grids. The resulting ends have type $A$
and differ by $V$. Join them by the walk of Lemma~\ref{walk}.
For odd $j$ connect the left ends instead by the same rule
after a half-turn, as detailed below.

\begin{lemma}
All nonconsecutive centres have distance greater than $\sec t$
for sufficiently small $t$, uniformly in $J,L$.
\end{lemma}
\begin{proof}
First include the initial step of each right link in its
row. Nonconsecutive horizontal separations within a row
are at least $2D$. Rows at least two apart have vertical
separation at least $2y-1/2$. In adjacent rows like types
have separation at least $y>\sec t$. Unlike types have
vertical separation $y+1/2$ or $y-1/2$ and horizontal
separation at least $D-|x|$. In the latter case the squared
distance is at least
\[
 (D-|x|)^2+(y-1/2)^2\ge1+t^2+90t^3>\sec^2 t
\]
for small $t$, by Lemma~\ref{walk}.

We give the remaining checks in the limiting geometry. Every
comparison below has a fixed strict margin. Each extended
row ends at $(D,-1/2)$ relative to its right endpoint $P_j$,
and the link descends vertically to $(D,-39.5)$. From the
second link step onward the link is separated from earlier
rows horizontally by at least $28D$, and from later rows
vertically by at least two. In its own row the next point
after the extension has distance $\sqrt3$ from $P_j$,
and subsequent points are farther away.

Consider a right connection relative to $P_j$. Below the
links come the two nearly vertical groups of eight steps.
Each stays within three horizontal units of its link line,
since $8\sin20^\circ<3$. Each advances vertically by more
than $0.9$ per step in absolute value. They cannot meet the
rows, and their two strips are disjoint. The central walk
runs between the bottoms of these groups. Its horizontal
coordinate is nondecreasing. It first descends by steps
of $1/2$ or one, then ascends by steps of $1/2$ to a point
one unit above its beginning. Its first and last oblique
steps separate the adjacent groups from its interior:
on the descending part every vertex after the first step
is at least $1/2$ below the initial vertex, so is vertically
more than $1.4$ from every strictly higher point of the
initial group. The corresponding assertion holds on the
ascending part for the final group. The ascending part
is horizontally at least $11D-3$ from the initial group
and the descending part at least $17D-3$ from the final
group. Within the central walk two oblique steps advance
by $2D$ horizontally, and a consecutive vertical and oblique
step have resultant length $\sqrt3$. Any three successive
steps advance by at least $2D$ horizontally. This checks
all nonconsecutive pairs within the connection.

Different right connections begin at indices separated by
at least two. Their horizontal spans, including links, stay
within four units of the interval from $P_j$ to $P_{j+1}$
in horizontal projection. Thus they are separated by at
least $28D-8$ horizontally. The parts below the links also
stay well to the right of all earlier rows, and far below
the remaining rows. These bounds are uniform under small
perturbation: each connection has fixed size, the horizontal
increment between rows stays above $23$, the vertical
increment above one, and the rows extend only to the left
of their extended ends.

Finally put $U=(-(2L+1)D,-1/2)$. The half-turn
$z\mapsto(J-1)V+U-z$ preserves the original rows as a family
and interchanges types, reversing the row indices. For the
left connections take images of right connections of the
corresponding reversed pairs. Their initial indices before
reflection need only have spacing at least two, as in the
preceding checks. Each connection lies within distance $86$
of one of the two row ends on its side, by the link and walk
lengths. The lines through the right and left ends parallel
to $V$ are separated by
\[
       |\det(V,U)|/|V|\ge ((2L+1)D-26)/26>174
\]
since $|V|<26$ and $y\ge1$. Thus opposite connections
cannot interfere.
\end{proof}

A whole-side step gives a valid contact and the clearance
in the lemma exceeds twice the circumradius. The alternating
connections therefore give a path with no other contacts.
The cells lie in a fixed-radius enlargement of the
parallelogram spanned by $(-2LD,0)$ and $(J-1)V$.
The perimeter is $O(\sqrt n)$ and the area is
\[
         2LD(J-1)y\le Dn(1+t^2)+O(\sqrt n+nt^3).
\]
Truncate the path to $n$ cells, possible since the rows alone
provide at least $n$. This proves Theorem~\ref{main}.

\medskip
The supporting file \texttt{Item21OddSharp.lean} checks the
tree count, the arithmetic of the forbidden ends and improved
edges, the height implication from the two squared distances,
the absorption of bad centres and the final row clearance
inequality. The Voronoi estimates, geometric counting,
walk construction and asymptotic estimates are hand proofs.


\begin{thebibliography}{9}
\bibitem{O} P. Gaur, The cost of whole-side connectivity for
odd regular polygons near the disk limit, companion manuscript
(2026), Paper 045.
\bibitem{KK} Enumeration of generalized
polyominoes, \href{https://arxiv.org/abs/math/0605144}{arXiv:math/0605144} (2006).
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}